\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,hmargin=1.14in,top=1.02in,bottom=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Secants of Chow varieties of split forms and the quadratic exception},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfkeywords={Chow variety, secant dimension, split form, nondefectivity, interpolation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{lemma*}{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\Split}{Split}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\GL}{GL}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\spn}[1]{\langle #1\rangle}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\sect}[1]{\S\ref{#1}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\allowdisplaybreaks[1]

\title{Secants of Chow varieties of split forms\\and the quadratic exception}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
For all positive integers \(n,d,r\), the \(r\)th secant of the Chow
variety of split forms of degree \(d\) in \(n\) complex variables has
the expected dimension except when \(d=2\) and \(2\le r<n/2\).
For \(d=2\) its affine cone consists of the symmetric matrices of rank
at most \(2r\). This proves the conjecture of Arrondo and Bernardi
in the formulation of Torrance.

At the spanning threshold, requiring one more product to vanish on a
hyperplane can lower the trace count by more than the total excess.
We obtain finer corrections by letting factors coincide on restriction
and lifting the resulting relations to the kernel. General cofactor
lists interpolate modulo any fixed subspace. For linked directions
we prove an insertion bound for sums of invariant families. On later
cuts, pairing multipliers adjusts the count by one. Uniform estimates
leave a finite calculation with exact integers and \(150\) matrix
rank certificates.
\end{abstract}

\section{Introduction}\label{sec:intro}

How many products of linear forms are needed to express a general
sextic in six variables as a sum? The answer is fifteen. The affine
tangent spaces at fourteen general products are independent, and
those at fifteen span by Torrance's theorem for \(r\le35\) in degrees
at least three~\cite[Theorem~1.4]{Tor}. The spanning assertion
illustrates a difficulty with hyperplane restriction.

At \((n,d,r)=(6,6,15)\) the tangent count is \(465\) in dimension
\(462\). On a hyperplane with equation \(x\), a general product
contributes twenty-five directions. A product containing the equation
once contributes five, since only variations of that factor survive.
With \(f\) products of the first kind and the rest of the second,
the trace count is \(75+20f\). Sextics on the hyperplane form a space
of dimension \(210\), leaving \(252\) dimensions in the kernel.
Separate rank tests on the trace and kernel can certify spanning
with these counts only if the trace count lies in \([210,213]\).
Yet it jumps from \(195\) to \(215\) as \(f\) goes from six to seven.

In one of the seven uncut products, say \(ABF\), let \(B=A+x\).
The two factors agree on restriction, lowering the trace count from
\(215\) to \(211\). Varying \(A\) and \(B\) in turn by a linear form
\(M\) gives tangent vectors whose difference is \(BFM-AFM=xFM\).
These differences span six dimensions. Two directions, \(xFA\) and
\(xFB\), already arise by replacing a factor by \(x\). The other
four replacements are independent modulo \(F\). The net gain of
four raises the kernel count from \(250\) to \(254\) in dimension
\(252\). We must still prove spanning on both sides.

Let \(V=\C^n\) be the space of linear forms. The Chow variety
\(\Split_d(\C^n)\subset\PP(\Sym^d V)\) parametrizes their products.
We denote by \(\sigma_r\) the closure of the union of the spans of
\(r\) points. Its affine cone \(X_{n,d,r}\) is the Zariski closure of
\[
  \left\{\sum_{i=1}^r\prod_{j=1}^d L_{ij}\ \middle|\ L_{ij}\in V\right\},
\]
since a coefficient can be absorbed into one factor of each product.
The ambient dimension and the number of parameters in one product,
including its scalar, are respectively
\[
 N(n,d)=\binom{n+d-1}{d},\qquad s(n,d)=1+d(n-1).
\]

\begin{theorem}\label{thm:main}
For all positive integers \(n,d,r\), put \(h=\min(n,2r)\). Then
\[
 \dim X_{n,d,r}=
 \begin{cases}
    \min\{N(n,d),\,r s(n,d)\}, & d\ne 2,\\[2pt]
    h(2n-h+1)/2, & d=2,
 \end{cases}
 \qquad
 \dim\sigma_r(\Split_d(\C^n))=\dim X_{n,d,r}-1 .
\]
The defective cases are exactly \(d=2\) and \(2\le r<n/2\).
\end{theorem}

Arrondo and Bernardi~\cite[Introduction]{AB} proposed nondefectivity
away from quadrics. Torrance specified the exceptional ranks in
\cite[Conjecture~1.4.4]{Thesis} and \cite[Conjecture~1.1]{Tor}.
Their projective parameter is \(n-1\) in our notation.
Since the image of the sum map contains a dense open subset of its
closure, the theorem gives the generic Chow rank
\(\ceil{N(n,d)/s(n,d)}\) for \(d\ne2\) and \(\ceil{n/2}\) for \(d=2\).

Nondefectivity was known for all cubics and all quaternary forms of
degree at least three~\cite[Theorem~1.2]{TV}. For \(d\ge3\), Blomenhofer
and Casarotti~\cite[Theorem~4.7]{BC} proved nondefectivity up to
\(N/s-s\) and generic rank at most \(N/s+s\), where \(N=N(n,d)\)
and \(s=s(n,d)\). Between these bounds lie the last rank
\(\lfloor N/s\rfloor\) at which we expect independence and the first
rank \(\lceil N/s\rceil\) at which we expect spanning. When \(s\mid N\),
one missing dimension at their common value would change the generic rank.

\subsection{The differential and the two critical ranks}\label{sec:diff}

For \(V\) of dimension \(t\) write \(R_e=\Sym^e V\). Dimensions are
vector dimensions. Generality means membership in a nonempty Zariski
open subset of the given irreducible parameter space.

Varying the factors of \(F=L_1\cdots L_e\) one at a time gives the
differential image
\[
                    T(F)=\sum_{i=1}^e (F/L_i)V .
\]
The factors are labelled, so \(F/L_i\) means omission of a slot.
For \(t\ge2\) and pairwise nonproportional factors, reduction of a
relation \(\sum_i(F/L_i)M_i=0\) modulo \(L_i\) forces \(M_i\) to be
a scalar multiple of \(L_i\). The only condition on the scalars is
that their sum vanish. Hence \(\dim T(F)=et-(e-1)=s(t,e)\).

The image of the differential of the sum map is the sum of these
spaces, so the generic rank is at most \(\min(N,rs)\). For \(d\ge3\) we need
independence at \(r_-=\floor{N/s}\) and spanning at \(r_+=\ceil{N/s}\).
Deleting or appending products gives all \(r\). When \(r_-=r_+\)
one test suffices.

We recall why the generic differential rank of a complex polynomial
map gives the dimension of its image closure. The output entries
generate the coordinate algebra of the closure, so a maximal
algebraically independent subset has cardinality equal to this
dimension. Extend it to a transcendence basis of the rational function
field of the inputs. The corresponding derivations extend through the
remaining separable algebraic extension, proving independence of the
chosen differentials. Differentiating minimal polynomials over the
field of the chosen entries puts the other output differentials
in their span.

\subsection{Initial cases and classical inputs}\label{sec:bases}

The cone is a line for \(n=1\) and is all of \(V\) for \(d=1\).
The binary case follows since every binary form splits over \(\C\).

For quadrics, each product has symmetric matrix rank at most two.
Conversely, diagonalization by congruence allows us to group the
squares in pairs using
\(A^2+B^2=(A+\mathrm i B)(A-\mathrm i B)\), leaving a square if necessary.
Thus the cone is the closed locus defined by the minors of order \(h+1\).
A tensor of rank \(h\) is determined by its image \(h\)-plane and a
nondegenerate symmetric tensor on that plane. The dimensions add to
\(h(n-h)+h(h+1)/2=h(2n-h+1)/2\), and lower ranks are limits by
diagonal specialization. When \(2r<n\), the dimension is strictly
less than \(N(n,2)\). Subtracting it from \(r(2n-1)\) gives
\(2r(r-1)\), which vanishes for one product and is positive for two
or more. This gives precisely the exceptions in Theorem~\ref{thm:main}.

Torrance and Vannieuwenhoven~\cite[Theorem~1.2]{TV} treat all cubics
and all quaternary forms of degree at least three. In three variables
Shin~\cite{Shin} treated the second secant, which settles degrees
three through five, and Abo~\cite{Abo} completed the case \(d\ge6\)
as described in \cite[\S5.2.1]{TV}. These results concern ordinary
tangents. The projective space of linear forms has dimension \(t-1\),
and passing to the affine cone adds one to the secant dimension.

One can also see the ternary cases \(d=4,5\) directly by interpolation.
Take \(F\) with \(d\) distinct factors in \(\spn{x,y}\), and let
\(G=\prod_{\alpha^d=1}(z+\alpha x+\alpha^{-1}y)\).
Then \(T(F)\) consists of all \(A_d(x,y)+zB_{d-1}(x,y)\), since
the omissions span the binary forms of degree \(d-1\).
The pairwise intersections of the lines of \(G\) are
\[
             [1:\alpha\beta:-(\alpha+\beta)]\qquad(\alpha\ne\beta).
\]
Distinct unordered pairs give distinct points. For each of the \(d\)
possible products \(\alpha\beta\) there are at most two such pairs,
so at a fixed direction the values at the corresponding points can
be prescribed by an affine linear function of the last coordinate.
Binary interpolation prescribes \(A_d\) and \(B_{d-1}\) independently
at the \(d\) directions. Thus \(T(F)\) takes arbitrary values at all
\(\binom d2\) intersections. The kernel of evaluation contains
\(T(G)\) and has dimension \(N(3,d)-\binom d2=2d+1=\dim T(G)\).
Thus two tangents span.

We also use the double point theorem of Alexander and Hirschowitz
\cite{AH} in the formulation and proof of Brambilla and Ottaviani
\cite[Theorem~1.1]{BO}. For \(b\) general linear forms it gives
\[
 \dim\sum_{i=1}^b L_i^{e-1}V=\min\{bt,N(t,e)\}
 \quad\text{if}\quad
 \begin{cases}
    e\ge5,\ t\ge3,\quad\text{or}\\
    e=3,4,\ t\ge6 .
 \end{cases}
\]
Indeed the dual conditions are vanishing of all first derivatives at
the \(L_i\), including the values by Euler's identity. The stated
ranges avoid every exception of the theorem. These published
interpolation and secant results are the only external inputs of
this kind.

\subsection{The first restriction}\label{sec:strategy}

For \(n\ge5,\ d\ge4\) we argue by strong induction on \(n+d\).
Restriction modulo \(x\) lowers the number \(n\) of variables by
one, while dividing the kernel by \(x\) lowers the degree \(d\) by
one. We call the two spaces the trace and the residual.

Making one more product divisible by the hyperplane equation lowers
the ordinary trace count by \((d-1)(n-2)\). For a smaller correction we
arrange coincidences in projection. A relation among the restricted
vectors lifts to a multiple of the hyperplane equation and so gives
a residual form of degree \(d-1\). In the opening example the two
ranks we need are given by
\[
             \min(211,210)+\min(254,252)=210+252=462 .
\]
The four extra residual directions here come from a single product
as in \sect{sec:multiple}. We verify both ranks in \sect{sec:root}.
More generally, we may give several products common factors in
projection. For any fixed subspace, general ordinary cofactor lists
interpolate modulo that subspace. The extra directions from shared
factors remain linked. We handle these groups by an insertion
estimate, containment or a further restriction.

On later cuts, pairing two multiplier spaces can lower the trace
count by one. In \sect{sec:ternary} we use this correction whenever
the current degree is even. The estimates of
\sect{sec:infinite} leave a finite range for the computer-assisted
argument of Sections~\ref{sec:finite}--\ref{sec:matrix}. Every appeal
to induction, including those at fixed \(n\), decreases \(n+d\).

\section{Interpolation in the symmetric power}\label{sec:interpolation}

Suppose one factor of a product is the equation of the hyperplane.
Varying this factor separately from the others gives \(T(xP)=PV+xT(P)\).
Only the multiples of the remaining product survive on the hyperplane.
If no factor vanishes there, replacing each factor in turn by the
hyperplane equation gives, after division, the cofactors. For a
general list of cofactors of fixed length, the rank gained on adding
it to a fixed sum depends only on the codimension of that sum.
For multiples we shall also use invariance under changes of variables.

In degree \(e\) the following spaces will occur alongside \(T\).
We call the dimension assigned to a summand before forming the sum
its \emph{charge}. Here \(P,G,F\) are split forms of degrees
\(e-1,e+1,e\), respectively.
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
Symbol & Subspace of \(R_e\) & Charge\\
\midrule
\(B(P)\) & \(PV\) & \(t\)\\
\(C(G)\) & \(\spn{G/L_i:1\le i\le e+1}\), where \(G=\prod_i L_i\) & \(e+1\)\\
\(D(F)\) & \(\C F\) & \(1\)\\
\bottomrule
\end{tabular}
\end{center}
Reduction modulo the omitted factors proves independence of the
cofactors in \(C(G)\) for distinct general directions. Unless we
specify a relation between parameters, we choose them independently.
A list of total charge \(c\) has \emph{maximal rank} if its sum has
dimension \(\min(c,N(t,e))\). We call the list \emph{subabundant}
if \(c\le N(t,e)\), and \emph{independent} if its sum has dimension
\(c\). In each application we prove the required rank.

In the double point ranges of \sect{sec:bases}, a pure list of \(B\)'s
has maximal rank by specializing its multipliers to powers.
Also \(B(P)\subseteq T(PL)\) for a fresh \(L\). Thus \(a\) ordinary
\(T\)'s and \(b\) ordinary \(B\)'s are independent whenever \(a+b\)
ordinary tangents are independent.

\subsection{Additions to an arbitrary fixed space}\label{sec:free}

We call a list \emph{free} if, for each fixed \(Z\subseteq R_e\),
a general choice of its parameters adds the smaller of its charge
and \(\codim Z\) to \(Z\). Thus we can choose all other spaces
first and then append free lists one at a time.

\begin{lemma}\label{lem:cofactor}
Fix a subspace \(Z\subseteq R_e\). Let \(G=\prod_{j=1}^{b}L_j^{m_j}\)
with positive integers \(m_j\) of sum \(e+1\) and general \(L_j\).
For any \(I\subseteq\{1,\ldots,b\}\) the columns \(G/L_i\), \(i\in I\),
add \(\min(|I|,\codim Z)\) dimensions to \(Z\). In particular, for
distinct general factors \(C(G)\) is free.
\end{lemma}

\begin{proof}
We reduce the problem to evaluating monomials at general points.
We need the set of monomials to be closed under taking divisors
so that we can remove a common numerator after polarization.

Choose \(k=\min(|I|,\codim Z)\) independent functionals annihilating
\(Z\). The case \(k=0\) is immediate. Each functional
\(\varphi\) determines a homogeneous polynomial of degree \(e\) on
\(V\) by \(L\mapsto\varphi(L^e)\), and polarization recovers
\(\varphi\). We dehomogenize in coordinate zero and translate the
remaining coordinates by an indeterminate vector \(c\). Consecutive
powers of \(e+1\) as coordinate weights give distinct weights to all
monomials through degree \(e\), which we order by increasing weight.

Write \(A_\alpha(c)\) for the column of coefficients at exponent
\(\alpha\) in the \(k\) translated polynomials. We claim that the
pivot columns over \(\C(c)\) are indexed by a lower set \(\Lambda\)
in the coordinatewise order. Indeed, for a nonpivot we have
\(A_\alpha=\sum_{\beta<\alpha} b_\beta(c) A_\beta\), where the sum
is in weight order. Differentiation in \(c_i\) gives the claim via
the identity
\[
 \partial_{c_i} A_\beta=(\beta_i+1) A_{\beta+\epsilon_i}
\]
with columns outside the degree bound understood to be zero.
Whenever \(\alpha+\epsilon_i\) is in range, the terms obtained by
differentiating either \(b_\beta\) or \(A_\beta\) involve only columns
earlier than \(\alpha+\epsilon_i\). Thus the nonpivots are upward
closed within the degree bound. The pivots remain the same for
general complex \(c\), since only finitely many minors are involved.

After row reduction each row begins with its pivot monomial, and
the remaining terms have strictly larger weight. We scale each affine
coordinate by a parameter raised to its weight and divide each row
by the power corresponding to its pivot. At zero only the pivot
monomials remain. Homogenizing back to degree \(e\), we see that
for nonzero parameter the operations were invertible changes of
basis and linear changes of coordinates on \(V\).

We now polarize the limiting monomials at \(m_j\) copies of each
\((1,v_j)\), omitting one copy of \((1,v_i)\) in column \(i\in I\).
Up to nonzero row constants the entry at \((\alpha,i)\) is
\[
 [\zeta^\alpha]\,\frac{\prod_{j=1}^{b}(1+v_j\cdot\zeta)^{m_j}}
                            {1+v_i\cdot\zeta}.
\]
Here the lower set property enters. On \(\Lambda\), multiplication
by the common numerator is a unit triangular row operation. Indeed,
the coefficient at \(\alpha\) uses only those at \(\beta\le\alpha\)
coordinatewise, and the numerator has constant term one. Its
dependence on the \(v_j\) is immaterial since it is the same in
every column. Removing it eliminates the multiplicities and leaves
the reciprocal, whose coefficient is
\((-1)^{|\alpha|}|\alpha|!\,v_i^\alpha/\alpha!\).

The evaluation vectors of \(k\) distinct monomials span by linear
independence of the monomials as polynomials. Thus evaluation at
the \(|I|\) general points \(v_i\) has rank \(k\). A nonzero limiting
minor persists for general nonzero parameter. Undoing the coordinate
changes on the input vectors gives the desired rank modulo \(Z\).
Intersecting the resulting nonempty open sets treats all the finitely
many choices of \(I\) simultaneously.
\end{proof}

\begin{corollary}\label{cor:triple}
A single \(D\) is free. In degree \(e\ge2\), two \(D\)'s sharing a split
factor of degree \(e-2\) and having separately varying quadratic factors
are free together. So are the three columns
\[
                  RLA,\qquad RLB,\qquad RAB,\qquad \deg R=e-2 ,
\]
where \(R\) is split and all factors are general subject to the indicated
sharing.
\end{corollary}

\begin{proof}
Products span \(R_e\), proving the one-column assertion. If the two
products in the second assertion share one more factor, they are two
specified cofactors of a product of degree \(e+1\). It suffices by
openness to prove the assertion at this specialization. The three
displayed columns are themselves cofactors of \(RLAB\), obtained by
omitting \(B,A,L\), respectively. Both claims now follow from
Lemma~\ref{lem:cofactor}.
\end{proof}

\subsection{An insertion bound}\label{sec:insertion}

For \(t\ge3\) and \(e\ge2\), a multiplier space \(PV\) is not free.
Indeed, for fixed \(x\ne0\), the space \(xR_{e-1}\) has codimension
\(N(t-1,e)\ge t\), yet its intersection with \(PV\) contains \(xP\).
When we add \(PV\) to a general sum of spaces from families invariant
under changes of variables, a nonzero intersection forces a bound
on the codimension of the sum.

The argument is a form of the stationarity lemma of Blomenhofer
and Casarotti~\cite[Lemma~3.2]{BC}. For several families see also
their work on joins~\cite[Theorem~3.3 and Lemma~3.6]{BCJ}.
We prove the estimate for a single insertion directly, keeping track
of the successive increments when there is only one family.

\begin{lemma}\label{lem:insert}
Let \(U=U_1+\cdots+U_b\), where the \(U_i\) and a \(q\)-plane \(W\)
are general members of a product of irreducible \(\GL(V)\)-invariant
families in Grassmannians of \(R_e\). Let \(M\) bound the dimensions
of the \(U_i\). Then
\begin{equation}\label{eq:margin}
 N(t,e)-\dim U>(q-1)M\quad\Longrightarrow\quad U\cap W=0 .
\end{equation}
When all the spaces, including \(W\), belong to one family, the
threshold can be replaced by \(q(q-1)/2\). More precisely, if
\(\rho=\dim(U\cap W)>0\), then
\[
   \codim U\le (q-\rho)M,\qquad
   \codim U\le\binom{q-\rho+1}{2}\quad\text{in the one-family case}.
\]
\end{lemma}

\begin{proof}
Suppose the generic intersection has positive dimension and \(U\)
is proper. We first show that for at least one type of summand
already present, adjoining one more general member strictly increases
the generic intersection dimension.

If no type had this property, we could fix a general \(W\) and
exchange any one summand for an independent copy without changing
the intersection. Indeed, the two intersections in \(W\) lie in the
intersection for the enlarged list containing both copies. All three
have the same dimension, so they coincide. Two general lists are
related by a succession of such exchanges, one slot at a time.
The finitely many generic conditions hold on a common dense open set.
Fixing \(W\) and the first list generally leaves a dense open set of
second lists whose sums all contain the same nonzero intersection
of \(W\) with the first sum.

On the open set of maximal sum rank, membership of any fixed vector
in the sum is closed by minors. The intersection of all sums on this
invariant open set would therefore be a nonzero proper invariant
subspace of \(R_e\). This is impossible. Diagonal changes separate
monomials by interpolation, and elementary shears transfer one unit
of exponent at a time in characteristic zero.

The argument applies afresh as long as the enlarged sum is proper.
Starting at \(\rho>0\), the intersection can increase strictly at
most \(q-\rho\) times, since at dimension \(q\) the sum must be full.
Each addition contributes at most \(M\) dimensions. In a single
family the next summand has the same generic intersection dimension
as the test space. The first increment in the sum is therefore
\(q-\rho\), and the increments decrease strictly until they reach
zero. Their sum gives the triangular bound.
\end{proof}

Quadrics attain the triangular bound for every \(0<\rho<t\).
Let \(S\) be spanned by \(\rho\) general letters and take \(U=SV\),
\(W=LV\) with \(L\notin S\). Reduction modulo \(S\) gives
\(U\cap W=LS\) and \(\codim U=\dim\Sym^2(V/S)=\binom{t-\rho+1}{2}\).

For \(c\) successive insertions of \(q\)-planes from one family,
the codimension before the last insertion is at least the initial
codimension minus \((c-1)q\). A bound that suffices at this stage
suffices throughout. A first member has its known dimension, and we
may also begin with a batch already proved independent.

\section{Restriction and corrections by one dimension}\label{sec:cut}

We can now ask how to divide the charge between trace and residual.
The interpolation results tell us which residual columns we may
set aside until the other summands have been proved independent.

Fix \(x\in V\setminus\{0\}\), put \(m=t-1\), and use a bar for
restriction to the symmetric algebra of \(V/\C x\). For a subspace
\(U\subset R_d\), restriction and division by \(x\) give
\begin{equation}\label{eq:cut}
 \dim U=\dim\overline U+\dim\{F\in R_{d-1}:xF\in U\}.
\end{equation}
The spaces on the right are the \emph{trace} and the \emph{residual}.
A relation in the trace lifts to a multiple of \(x\), and division
gives a residual vector. Thus the residual of a sum can be larger
than the sum of the individual residuals. The following table gives
the contributions of ordinary tangents and multipliers.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Input & Trace in \(m\) variables & Residual in \(t\) variables\\
\midrule
Ordinary \(T(F)\) & \(T(\overline F)\) & \(C(F)\)\\
\(T(xP)\) & \(B(\overline P)\) & \(T(P)\)\\
Ordinary \(B(P)\) & \(B(\overline P)\) & \(D(P)\)\\
\(B(xJ)\) & \(0\) & \(B(J)\)\\
\bottomrule
\end{tabular}
\end{center}
The residual degree is \(d-1\). In the first row, varying the omitted
factor gives \(x\) times each cofactor. In the second, only variations
of the cutting factor survive on the trace. The two charges in each
row add to the input charge.

The two ranks can be proved by different specializations. Indeed,
we use polynomial generators on irreducible spaces of labelled
factors and full-rank frames for planes, so rank lower bounds are
open by minors. The parameters in the table map dominantly to the
trace and residual data separately. The two nonempty open conditions
therefore hold simultaneously on a nonempty open set. A further
specialization on the trace proves an open condition in its own
parameter space. We verify this freedom for each linked construction
below. For residual columns obtained by a limit, clearing denominators
in a nonzero limiting minor gives the rank bound for general nonzero
parameter. The special point used here need not attain the trace rank.

It remains to decide how to divide the charge. For input charge
\(c=N(t,d)+E\) and trace charge \(c_T=N(m,d)+e\), Pascal's identity
gives residual charge \(c-c_T=N(t,d-1)+E-e\). By the formula
\(2\min(a,b)=a+b-|a-b|\), the sum of the two target ranks falls
short of \(\min(c,N(t,d))\) by \((|e|+|E-e|-|E|)/2\).
Thus the two bounds in \eqref{eq:cut} give the target precisely
when the discrepancies have the same sign or one is zero, that is,
\begin{equation}\label{eq:sign}
                   \min(0,E)\le e\le\max(0,E).
\end{equation}

We often prove independence of the nonfree residual summands
by enlarging them. If \(c_R\) is the enlarged charge,
\(D_{\rm drop}\) the increase and \(F\) the free charge, then
\[
 c_T+c_R-D_{\rm drop}+F=c,\qquad
 N(t,d-1)-c_R=F-D_{\rm drop}-E+e .
\]
The second identity measures the room for insertion. Independence
of the enlarged list leaves \(c_R-D_{\rm drop}\) independent
dimensions on passage to the prescribed subspaces. Appending the
free columns then gives the required rank even when the residual
charge exceeds capacity.

\subsection{Pairing two multipliers}\label{sec:pair}

To lower the trace charge by one we shall arrange for two multiplier
spaces to meet in a line on the hyperplane. For a split \(U\) of
degree \(d-2\), set \(Z=U(AV+BV)\).
Its charge is \(2t-1\), since \(AV\cap BV=\C AB\) for independent
\(A,B\). Setting \(A=x\) gives one general \(B\)-space on the trace
and \(B(U)\) in the residual. These exhaust the charge.

To obtain one such \(Z\) from two \(B\)-spaces in projection, take
the multipliers
\[
             RLA,\qquad R(L+\lambda x)B,\qquad \deg R=d-3 .
\]
The trace has common multiplier \(\overline{RL}\) and free projected
letters \(\overline A,\overline B\). Two lifts of its common column give
\[
       \frac{R(L+\lambda x)BA-RLAB}{\lambda x}=RAB .
\]
Together with the two ordinary residual lines, the limit at \(\lambda=0\)
is \(RLA,RLB,RAB\). These three columns are free by
Corollary~\ref{cor:triple}. The trace has lost one dimension and the
residual has gained one. Distinct pairs use independent factors.

\subsection{Binary traces}\label{sec:binary}

At the last restriction the rank of the trace can be read off by
binary interpolation. In two variables \(B\) has charge two and
\(Z\) has charge three. Two \(B\)'s with a common multiplier of
degree \(d-3\) and independently chosen private quadratics have charge
four. Indeed, coprimality of the quadratics makes the sum of their
linear multiples the full binary cubic space.
For each of these three types, of dimension \(j\), specialize the common
multiplier to \(L^{d-j+1}\) at a distinct direction \(L\). This includes
individual \(B\)'s already required to have power multipliers.
The spaces become
\[
                         L^{d-j+1}R_{j-1}.
\]
In the dual space of degree \(d\) binary forms, their annihilators
prescribe a zero of order \(j\) at the corresponding point, as is seen
by taking \(L\) as the first coordinate. Divisibility by the product
of the corresponding powers leaves dimension
\(\max(0,d+1-\sum j)\) in the common annihilator. This proves maximal
rank for either sign of the discrepancy.

For \(h\) multipliers left off a ternary cut, the trace and free
residual charges are \(2h\) and \(h\), respectively. These counts
include whole pairs with private quadratics by the cubic calculation
above and Corollary~\ref{cor:triple}. Each new pairing of two
unlinked multipliers as in \sect{sec:pair} transfers one dimension
to the residual. With \(\ell\) such pairings the charges become
\(2h-\ell\) and \(h+\ell\).

\section{Groups of products on the first cut}\label{sec:groups}

At the first cut there are only tangent spaces, so there are no
multipliers to pair. We arrange overlaps among projected tangent spaces
by giving several products common factors. Varying the lifts of those
factors recovers the overlap in the residual.

\subsection{Quadratic cores}\label{sec:cores}

Suppose each product has just two private factors. Replacing one
of them by a letter from another pair gives a tangent direction
common to the two products. There are four such choices per pair
of products. We first compute the overlap and then recover these
directions in the residual.

Let \(A_i,B_i\) be \(k\ge2\) private pairs of letters and put
\(P_i=A_iB_i\). We write \(G_k\) for the sum of \(T(UP_i)\) with
common split product \(U\) of degree \(d-2\). The corresponding
sum of multipliers \(B(UP_i)\), now with \(U\) of degree \(d-3\),
will be denoted by \(H_k\). For \(t\ge2k\) their charges are
\begin{equation}\label{eq:charges}
  \dim G_k=k s(t,d)-\delta_k,\qquad
  \delta_k=4\binom{k}{2},\qquad \dim H_k=kt .
\end{equation}
The \(H_2\) count also holds in three and two variables by coprimality.
With empty common product, \(H_k\) consists of ordinary \(B\)'s.

\begin{proof}[Proof of \eqref{eq:charges}]
The private variations span \(USV\), where \(S\) is the span
of the \(2k\) independent private letters. The dimension is
\(2kt-\binom{2k}{2}\).

The sum \(\sum_i P_i V\) is direct even after reduction modulo
any one common factor. Indeed, in \(q\ge k\) variables we can
specialize each pair to a single coordinate, \(A_i=B_i=X_i\).
The cubics \(X_i^2 X_j\) for \(1\le i\le k,\ 1\le j\le q\)
are distinct monomials. By openness the sum is therefore direct
for general pairs in \(t\) variables and simultaneously in the
finitely many quotients with \(t-1\ge k\) variables. This also
proves the \(H_k\) count.

Variation of a common factor \(u\mid U\) gives \((U/u)\sum_i P_i V\).
Modulo \(u\) all other variations vanish and \(U/u\) cancels.
By directness in the quotient the only multipliers lost are
multiples of \(u\), whose contributions already belong to \(USV\).
Thus each common factor adds \(k(t-1)\) dimensions, giving
\(2kt-\binom{2k}{2}+(d-2)k(t-1)=ks(t,d)-\delta_k\).
\end{proof}

Cutting \(G_k\) at a common factor gives \(H_k\) on the trace and \(G_k\)
of degree \(d-1\) in the residual, carrying the full loss \(\delta_k\)
there. Cutting \(H_k\) at a common factor gives zero trace and \(H_k\)
in the residual. The remaining common factors and private letters
are freely chosen on either side. An \(H_2\) left off the cut gives
\(H_2\) on the trace and two residual lines sharing \(d-3\) factors.
They are free by Corollary~\ref{cor:triple}.

We now realize \(G_k\) on the first trace and recover the \(\delta_k\)
lost trace dimensions in the residual.

For a common product \(U=\prod_{\nu=1}^b u_\nu\) and \(v\in\C^b\)
we write
\[
 U_v(\lambda)=\prod_{\nu=1}^b(u_\nu+\lambda v_\nu x),\qquad
 U[v]=\sum_{\nu=1}^b v_\nu\,U/u_\nu .
\]
If \(U_v(\lambda)M\) and \(U_{v'}(\lambda)M\) are tangent columns,
their difference divided by \(\lambda x\) gives a residual column
with limit \(U[v-v']M\). For an original product \(U_v(\lambda)P\),
the ordinary omission of its \(\nu\)th common factor gives the
limiting residual column \(U[e_\nu]P\), with \(e_\nu\) the
\(\nu\)th coordinate vector.

\begin{lemma*}[Separating the common omissions]
Suppose the \(b\ge1\) factors of \(U\) and \(\ell\) further letters
are general in \(t\) variables. To each squarefree product \(M\)
of degree \(r\) in the latter we assign a possibly empty list
\(C_M\) of vectors in \(\C^b\).
If \(1+\ell-r<t\), the columns \(U[v]M\), \(v\in C_M\), are
independent modulo \(U\) if and only if each \(C_M\) is independent.
\end{lemma*}

\begin{proof}
For fixed \(\nu,M\) we reduce modulo \(u_\nu\) and the \(\ell-r\)
letters omitted from \(M\). Only multiples of \((U/u_\nu)M\)
survive, and this product is nonzero in the quotient polynomial
ring since the discarded letters span none of its factors.
A relation thus gives, coordinate by coordinate, a relation in
each \(C_M\). The converse follows by linearity.
\end{proof}

\begin{lemma}\label{lem:W}
Suppose \(d\ge3\) and \(n-1\ge2k\). A group \(G_k\) on the first
trace can be obtained from \(k\)
ordinary tangents with a residual space \(W_k\) of charge
\(kd+\delta_k\) in degree \(d-1\). The limiting residual family is
invariant under the full linear group.
\end{lemma}

\begin{proof}
Only one common factor need vary. With \(U=zH\) we use the lifts
\(U_i=(z+\lambda c_i x)H\) for distinct scalars \(c_i\), keeping the
other common letters fixed across the group. For \(i<j\) each of
the four products \(M\) of one letter from each private pair gives
tangent columns \(U_i M,U_j M\), hence a residual column
\[
                  \frac{(U_i-U_j)M}{\lambda(c_i-c_j)x}=HM .
\]
As \(\lambda\to0\), these columns and the individual omissions
give \(W_k\) spanned by
\[
\begin{array}{ll}
 UA_i,\ UB_i & (1\le i\le k),\\
 (U/u)P_i & (u\mid U\text{ a labelled factor},\ 1\le i\le k),\\
 HM & (i<j,\ M\in\{A_i,B_i\}\{A_j,B_j\}).
\end{array}
\]
In the last row the product of the two sets means all four choices.

The last two rows are independent modulo \(U\) by the preceding
lemma, since \(1+2k-2<t\) even for \(t=2k\). For \(P_i\) the
vectors form the full coordinate basis, and for each \(M\) in
the last row there is just the coordinate vector of \(z\).
Cancellation of \(U\) in the first row leaves the independent
private letters. The count is
\(2k+(d-2)k+\delta_k=kd+\delta_k\). All full letters in the limiting
list are general and \(x\) has disappeared. This proves the asserted
invariance, including when several groups are used together.
\end{proof}

We shall use this description in two ways. In degree \(e\), the same
proof gives independence of the displayed columns of \(W_k\) in
any \(t\ge 2k\) variables, including \(t=2k\). Here \(\deg U=e-1\)
and the charge is \(k(e+1)+\delta_k\). Thus a further projection
preserves the full charge provided the trace has at least \(2k\)
variables. Alternatively, we can use the containment
\[
                        W_k\subseteq G_k
       \quad\text{in degree }e,\qquad \text{common product }H=U/z .
\]
In \(T(HP_i)\), replacing a private letter by \(z\) gives the first
row of the list. Replacing a factor of \(H\) by \(z\), or retaining
\(HP_i\) itself, gives the second. A replacement by a letter from
another pair gives the third. The \(G_k\) data are unrestricted,
with \(z\) free in addition. We call this passage to a containing
space \emph{promotion} and use it only when the containing list
is independent.

In the sextic example, grouping two of the seven uncut products
would lower the trace count by four. The four additional residual
columns would then share a factor.

\subsection{Three cubic cores with a loss of eleven}\label{sec:three}

Every loss obtained from quadratic cores is a multiple of four.
For the uniform estimates we need a loss relatively prime to four.
We let each pair of cubic cores share one letter, with a different
letter for each pair. The cores are
\[
                           abc,\qquad agh,\qquad bgf
\]
and have a common multiplier \(U\) of degree \(d-3\) for tangents
and \(d-4\) for multiplier spaces. In \(t\ge4\) variables the respective
charges are \(3s(t,d)-11\) and \(3t\).

To check the first count for the cores, take \(a,b,g\) among the
coordinates. The spaces \(abV,agV,bgV\) contribute \(3t-2\) monomials,
with \(abg\) counted only once. Modulo this sum the remaining generators
split into three parts involving just one of \(a,b,g\). The part for
\(a\) comes from \(acV,ahV\). Modulo \(b,g\) the letters \(c,h\)
are independent in \(t-2\) coordinates. Their linear multiples,
followed by multiplication by \(a\), contribute \(2(t-2)-1\).
The other two parts give the same, for a total of \(9t-17\).

The three cores have no relation with linear multipliers even in three
variables. Reducing modulo \(a,b,g\) in turn forces the multipliers
of \(abc,agh,bgf\) to be multiples of \(g,b,a\), respectively.
After cancellation of \(abg\) the assertion follows from independence
of \(c,h,f\). Thus each additional common factor contributes
\(3(t-1)\) by the reduction in \sect{sec:cores}, which also gives
the multiplier count. For \(d\ge5\) the two
common-factor cuts work as before. The first sends the tangent group
to a multiplier group on the trace and a tangent group in the residual.
The second sends the multiplier group entirely into the residual.

To realize this group on the first trace, assume \(n\ge6,\ d\ge5\).
The monomial \(abg\) belongs to the tangent spaces of all three
cubic cores. To distinguish its two differences in the residual,
we vary the lifts of two common factors.
In the notation of \sect{sec:cores}, member \(j\) has lift
\(U_{c_j}(\lambda)\). We assign the patterns
\((c_{1i},c_{2i},c_{3i})=(0,1,2),(0,2,1)\) to two different factors
and either pattern to each remaining factor. The table records the
monomials for which we take a difference in each pair.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Pair & \multicolumn{4}{c}{Shared cubic monomials \(M\)}\\
\midrule
\(1,2\)& \(abg\)&\(abh\)&\(acg\)&\(ach\)\\
\(1,3\)& \(abg\)&\(abf\)&\(bcg\)&\(bcf\)\\
\(2,3\)&       &\(agf\)&\(bgh\)&\(ghf\)\\
\bottomrule
\end{tabular}
\end{center}
Each entry \(M\) in row \(j,k\) gives the limiting residual column
\(U[c_j-c_k]M\). The lemma on common omissions in \sect{sec:cores}
applies since \(1+6-3<n\). Each of the three cores has the full
coordinate basis from the ordinary common omissions. Each shared
cubic other than \(abg\) has one nonzero difference vector.
For \(abg\) the two vectors have rows \((-1,-2)\) and \((-2,-1)\)
at the two distinguished factors, with determinant minus three.
This proves independence modulo \(U\). The remaining omissions
are \(U\) times nine distinct squarefree quadratics in the six
independent letters. Thus all \(3d+11\) columns are independent.
The limiting family is again invariant, so no injectivity through
a second quotient is needed.

\section{One multiple projected factor}\label{sec:multiple}

In the sextic example we can obtain the required four directions
without linking two products. We let two factors of one product
coincide in projection. The advantage is that the residual of this
product fits inside an ordinary tangent space of lower degree.
For higher multiplicities we shall also use specializations into
tangent spaces of the following form.

For a plane \(P\subset V\), put
\(Y_e(P)=(\Sym^{e-1}P)V\). This is the tangent at a product of \(e\)
distinct directions in \(P\), since their omissions form a basis of
\(\Sym^{e-1}P\) by reduction modulo the factors. Thus
\(\dim Y_e(P)=s(t,e)\). Write \(B^*\) for \(B\) with a power multiplier.

\begin{lemma}\label{lem:multiple}
Let \(t\ge3\) and \(1\le u\le d-2\). Put
\(J=\prod_{i=1}^{u+1}(A+c_i x)\) with distinct \(c_i\), and let \(F\)
be a product of \(d-u-1\) linear forms. Assume that \(\overline A\)
and the projected factors of \(F\) are nonzero and pairwise
nonproportional. Put \(P=\spn{A,x}\). The trace of \(T(JF)\) is
\(E_u=\overline A^{\,u}T(\overline A\,\overline F)\) of dimension
\(s(m,d-u)\). The residual contains the two spaces
\begin{equation}\label{eq:multiple}
       F(\Sym^{u-1}P)V,\qquad
       \spn{(F/L)J:L\text{ a factor of }F}.
\end{equation}
Their combined dimension is \(d+u(t-2)\).
For \(u=1,2\) they are contained in an ordinary tangent of degree
\(d-1\). For larger \(u\) their dimension is preserved under a
specialization placing them inside \(Y_{d-1}(P)\).
\end{lemma}

\begin{proof}
In projection each omission of a factor of \(J\) gives
\(\overline A^{\,u}\overline F\), while the other omissions give
\(\overline A^{\,u+1}\overline{F/L}\). This proves the trace assertion.

For any factorization \(J=L_0J'\) with \(L_0\) linear, the product
rule gives \(T(KF)=F Y_{\deg K}(P)+K T(F)\) for \(K=J\) and \(K=J'\).
As \(L\) ranges over the linear factors of \(F\), we have
\[
 \{Q:xQ\in T(JF)\}
   = F Y_u(P)\oplus J\spn{F/L}
   \ \subseteq\ T(J'F).
\]
Indeed \(xY_u(P)\subset Y_{u+1}(P)\), and replacing \(L\) in \(F\)
by \(x\) puts \(xJ(F/L)\) in \(T(JF)\). Replacing it by \(L_0\)
puts \(J(F/L)\) in \(T(J'F)\), proving the inclusion on the right.
Modulo \(L\) only the column \(J(F/L)\) survives, since no other
factor is proportional to \(L\). Thus the sum in \eqref{eq:multiple}
is direct, of dimension
\[
    1+u(t-1)+d-u-1=d+u(t-2)=s(t,d)-s(m,d-u).
\]
This exhausts the residual by \eqref{eq:cut}.

What depends on \(u\) is the freedom to vary \(J'F\). For \(u=1\)
the factor \(J'\) varies freely. For \(u=2\) the cut direction can
be the difference of any two independent factors after rescaling.
We explain below how a common change of coordinates returns this
direction to the prescribed one.

For \(u>2\) we specialize the factors of \(F\) to distinct directions
in \(P\) avoiding those of \(J\). Now \(T(J'F)=Y_{d-1}(P)\), and
the same reductions modulo \(L\) preserve the dimension of the
displayed direct sum. The projected factors of \(F\) may coincide
here. We use this specialization only for a minor of the explicit
residual columns, which are defined for all lifts. General projected
data give the trace rank separately.
\end{proof}

The same spaces recur if we restrict the trace again. For
\(E_u=A^uT(AF)\) we take the repeated letter to be the new cutting
direction \(y\). The trace vanishes and division gives
\(y^{u-1}T(yF)\), of the same dimension as \(E_u\) in the current
space. For \(u=1\) this is an ordinary tangent. For \(u>1\) we
specialize the factors of \(F\) to distinct directions in a plane
containing \(y\), all different from \(y\). The residual becomes
\(y^{u-1}Y_{d-u}(P)\subseteq Y_{d-1}(P)\) on that plane \(P\),
with dimension unchanged.

If we cut \(Y_d\) itself, we choose its plane to contain the cutting
direction. The trace is \(B^*\) and the residual contains \(Y_{d-1}\)
on the plane. The charges add to \(s(t,d)\). Finally, when the base
of \(B^*\) is the cutting direction, the trace is zero and the
residual is \(B^*\) in the lower degree.

Why are these choices compatible with a fixed cutting direction?
Each input list contains at most one exceptional space of type
\(E_u,Y\) or \(B^*\). In the residual a tangent may have a prescribed
factor, a plane may contain the cutting direction, or a power may
have that base. In each case this is the only constraint on a
direction. Cutting a common factor leaves the shortened groups
with unrestricted factors. The limiting \(W\)'s,
the cubic groups of \sect{sec:three} and the free triple of
\sect{sec:pair} have formulas independent of the cut.

Given a general enlarged space, we can choose a direction satisfying
its one constraint, using the difference of two chosen lifts when
\(u=2\). A common invertible change of variables carries that direction
to the fixed cut and preserves rank. The remaining residual families
are invariant, and their independent parameters realize the transformed
data. Hence the required open condition is nonempty at the fixed cut.
The map to the trace data is separately dominant, including the
projected power base for \(Y\).
At no stage do two prescribed planes have to contain the same direction.

\section{The ternary endpoint}\label{sec:ternary}

In three variables, binary interpolation determines the trace rank
for the lists we shall use. The residual is still ternary, so we
can repeat the restriction. A tangent with one factor on the cut
contributes two dimensions to the trace at every step. In even
degree the binary space has odd dimension, and a single pairing
of multipliers corrects the parity.

\begin{proposition}\label{prop:ternary}
Let \(d\ge100\). In three variables take \(a\le12\) ordinary tangents
and \(b\) multiplier spaces, including \(p\le d\) disjoint \(H_2\)
pairs among the \(b\). If \(a(2d+1)+3b=N(3,d)\), the list is independent.
\end{proposition}

\begin{proof}
We follow the ternary residual through ten successive restrictions.
By removing whole pairs and deferring free residual columns at each
step, we shall exhaust the prescribed pairs and leave enough
codimension for the insertion bound.

At degree \(e\) all \(a\) tangents have the cutting factor. With
\(h\) multipliers off the cut and \(z\) new pairings, the condition
for exact trace charge in \sect{sec:binary} is \(2(a+h)-z=e+1\).
Its unique solution with \(z\in\{0,1\}\) is
\[
       h=\floor{\frac{e+2}{2}}-a,\qquad
       z=\begin{cases}1 & e\text{ even},\\0 & e\text{ odd}.\end{cases}
\]
Among the multipliers off the cut we take as many whole \(H_2\)
pairs as possible up to \(\floor{(h-2z)/2}\), filling the remaining
places with unlinked multipliers. This reserves at least \(2z\)
unlinked multipliers for the construction of \sect{sec:pair}, which
gives \(z\) copies of \(Z\) in the trace. Every multiplier on the cut
has the cutting factor, shared within each surviving pair.

Binary interpolation gives full rank, with the contribution \(2a\)
present also in even degree. The residual retains the \(a\) tangents
and the multipliers on the cut with their surviving links.
The free lines, pairs of lines and possible triple have charge
\(h+z\). Since the trace is exact and there is no enlargement,
deferring them increases the difference between capacity and
remaining charge by \(h+z\), as in \sect{sec:cut}.

To justify the choices, note that \(d/2-16\le h\le d/2+1\) throughout.
Initially the number of unlinked multipliers is at least
\[
 \frac{(d+1)(d+2)/2-12(2d+1)}{3}-2d
                   \ \ge\ 10(d/2+1).
\]
The inequality holds at \(100\) and the difference increases thereafter.
Thus even ten maximal choices cannot exhaust the supply prematurely.
At each step we can take at least \(d/4-10\) whole pairs, or all
that remain. Since \(10(d/4-10)\ge d\), no links survive.

In two successive degrees \(e,e-1\) the two values of \(z\) sum
to one, so those of \(h+z\) sum to \(e+2-2a\). Thus the codimension
left by the remaining charges in degree \(d-10\) is
\[
   \sum_{i=0}^4(d-2i+2-2a)=5d-10-10a
       \ge 5d-130>4d-38=2s(3,d-10).
\]
The ternary result of \sect{sec:bases} gives independence of the
ordinary tangents. The last strict inequality is precisely what we
need to insert the remaining ordinary multipliers by \eqref{eq:margin}
with target size three. Returning through the ten cuts, we append
each deferred free list once independence has been established for
the rest of its residual. Equation~\eqref{eq:cut} then proves the
assertion.
\end{proof}

\section{The unbounded ranges}\label{sec:infinite}

We now follow the traces at fixed degree. On the first cut the
ordinary count can miss its target by a quantity of order \(dn\).
We correct it using the losses \(4\) and \(11\) of \sect{sec:groups}
where both are available. On subsequent cuts we can choose the
numbers of both tangents and multipliers. One congruence then gives
the exact trace charge. The choices must also leave enough room
to prove independence in each residual.

In high degree we can continue to the ternary endpoint just proved.
In lower degree we gradually reduce the tangent count to zero,
stopping where multipliers alone can fill the space exactly.

For \(4\le d<6000\), let \(w=w(d)\) be the least integer \(w\ge5\)
coprime to \(d\) with
\[
                    \frac{N(w,d)}{w}\ge50d^2(w+1)^2 .
\]
It exists by polynomial growth along \(w\equiv1\pmod d\). For instance,
\(w(4)=19197\). The large boundary allows uniform estimates in every
degree.

\begin{proposition}\label{prop:uniform}
Both critical ranks have the asserted dimension for \(d\ge6000\) and
\(n\ge5\), and for \(4\le d<6000\) and \(n\ge4w(d)+2\).
\end{proposition}

We settle the first residual separately, then choose all subsequent
trace counts before estimating the residual codimensions.

\subsection{The first cut}\label{sec:first}

For the step from \(t\) to \(m=t-1\) we normalize the ambient
dimension by the number of variables, the dimension of a multiplier
space. We shall use
\begin{equation}\label{eq:ratios}
 \begin{gathered}
 N_i=N(i,d),\qquad s_i=s(i,d),\qquad P_i=N_i/i,\qquad A_i=P_i/d,\\
 \frac{A_t}{A_m}=\frac{P_t}{P_m}=1+\frac{d-1}{t}.
 \end{gathered}
\end{equation}
For every trace dimension \(m\ge4\) used here,
\begin{equation}\label{eq:growth}
 P_m\ge10d^2t^2,\qquad P_m\ge50d^2t^2\quad\text{if }m\ge5 .
\end{equation}
Indeed the successive ratios of \(P_m/(d^2(m+1)^2)\) on increasing
\(m\) and \(d\), respectively, are
\[
          \frac{(m+d)(m+1)}{(m+2)^2},\qquad
          \frac{(m+d)d^2}{(d+1)^3}.
\]
Both ratios are at least one for \(m,d\ge4\). In lower degrees the
bounds therefore follow from the definition of \(w\). In high degree
it suffices to check the two corners \((m,d)=(4,6000),(5,6000)\).

Fix either critical \(r\), and put \(E=rs_n-N_n\), \(m=n-1\) and
\(L=(d-1)(m-1)\). If \(a\) products stay off \(x\) and each of the rest
has a factor \(x\), the uncorrected trace charge is
\(s_m a+m(r-a)=mr+La\). The real solution for charge \(N_m\) is
\[
 z=\frac{N_m-mr}{L}
   =\left(1-\frac{1}{dm+1}\right)A_m
      -\frac{m}{L}\left(r-\frac{N_n}{s_n}\right).
\]
To correct the excess from rounding up, we form \(p\) groups \(G_2\)
and \(q\) groups from \sect{sec:three} among the products off \(x\),
using the lifts of \sect{sec:groups}. The loss and the number of
linked members are respectively
\[
                       \Delta=4p+11q,\qquad \gamma=2p+3q .
\]

\paragraph{Case \(n\ge6,\ d\ge5\).}
The losses from zero to three cubic groups represent all four
residue classes modulo four. To allow for the largest of these
losses, three times eleven, we take \(a=\ceil{z+33/L}\).
The uncorrected excess \(mr+La-N_m\) then belongs to \([33,L+33)\).
With this excess as \(\Delta\), choose \(q\in\{0,1,2,3\}\) so that
\(11q\equiv\Delta\pmod4\). Now \(p=(\Delta-11q)/4\) is a nonnegative
integer and the trace discrepancy \(e_m\) is zero.

\paragraph{Case \(n=5\) or \(d=4\).}
Here the cubic construction is unavailable. With \(a=\ceil z,\ q=0\)
we can remove only a multiple of four, so we must allow for a
discrepancy of up to three dimensions. We obtain \(\Delta=4p\) by
rounding the uncorrected excess down to a multiple of four when
\(E>0\), and up when \(E<0\). To see that there is enough latitude
for this choice, we show that \(|E|>3\). In both cases \(s=s_n\)
satisfies
\[
                  6144N_n=(s+3)(s+7)(s+11)(s+15).
\]
Thus \(s\) divides \(6144E+3465\), a nonzero integer of absolute
value at most \(21897\) if \(|E|\le3\). But \(s>21897\) in these
ranges, using \(d\ge6000\) when \(n=5\) and \(w(4)=19197\) when
\(d=4\). Consequently \(e_m=mr+La-\Delta-N_m\) satisfies
\eqref{eq:sign} and \(|e_m|\le3\).

We still have to fit the groups among the uncut products. In both
cases \(\gamma\le(L+33)/2\), and we have
\begin{equation}\label{eq:first}
 \left|a-\left(1-\frac{1}{dm+1}\right)A_m\right|\le3,\qquad
                 \gamma\le a\le r,\qquad a\le A_m .
\end{equation}
The first inequality follows from \(|r-N_n/s_n|<1\), \(m/L\le1\)
and \(L\ge33\). For the remaining bounds, \eqref{eq:growth} gives
\(A_m/(dm+1)\ge3\) and \((1-1/(dm+1))A_m-3\ge(L+33)/2\).
For the comparison with the original rank we also use
\[
                \frac{N_n}{s_n}-\frac{mP_m}{dm+1}
                              =\frac{dP_m}{dm+1}.
\]
Thus the trace has counts \(a_m=a,\ b_m=r-a\), with the linked
members included in the tangent count.

We test the nonfree part of the residual using \(r-a\) ordinary
tangents of degree \(d-1\) and the limiting groups of \sect{sec:groups},
\(p\) of charge \(2d+4\) and \(q\) of charge \(3d+11\).
Here \(F=d(a-\gamma)\) comes from the ordinary cofactor lists and
\(D_{\rm drop}=0\). The codimension formula of \sect{sec:cut} gives
\begin{equation}\label{eq:rootroom}
                 d(a-\gamma)-E+e_m\ \ge\ P_m/2 .
\end{equation}
Indeed \eqref{eq:first} bounds the left side below by
\[
       \left(1-\frac1{dm+1}\right)P_m-3d
                         -\frac{d(L+33)}2-dn-3 ,
\]
and \eqref{eq:growth} gives the claim. Each nonfree dimension is at
most \(dn\), including \(3d+11\) when used. The room exceeds \((dn)^2\),
so repeated application of \eqref{eq:margin} gives independence.
The free cofactor lists now give the required residual rank.

\subsection{Integer counts on subsequent cuts}\label{sec:counts}

The first correction can affect two more cuts. At \(t=n-1\)
we cut the linked tangents at a common factor in each group, leaving
linked multipliers on the next trace. At \(t=n-2\), if we cut again,
a common cutting factor in each such multiplier group removes the
links from the trace. There are enough common factors since \(d\ge4\)
for \(G_2\) and \(d\ge5\) for the three cubic cores.

Only the first trace carries a loss \(\Delta_{n-1}=\Delta\) and a
possible discrepancy \(e_{n-1}\). We require \(\Delta_t=e_t=0\)
below \(n-1\), so the equation for the current counts is
\begin{equation}\label{eq:current}
                  s_t a_t+t b_t-\Delta_t=N_t+e_t .
\end{equation}

A congruence makes the next trace charge exact. We must also
control how fast the tangent count decreases, both to accommodate
the prescribed groups on the cut and to leave enough codimension
in the residual before adding the free columns.

Let \(m\) be the next trace dimension. In high degree we put
\(\eta_m=1\) for \(m\ge4\). In lower degree we restrict to
\(m\ge w(d)\) and put \(\eta_m=\min\{1,\tfrac43(1-w/m)\}\).
This factor decreases from one at \(4w\) to zero at \(w\), where
only multipliers should remain. We take the largest integer
\(a_m\le \eta_m A_m\) satisfying
\begin{equation}\label{eq:congruence}
 (d-1)a_m\equiv-N_m\pmod m,\qquad b_m=\frac{N_m-s_m a_m}{m}.
\end{equation}
The congruence expresses integrality of \(b_m\). Since
\(dN_m=m\binom{m+d-1}{d-1}\), \(N_m\) itself is a solution.
Subtracting it gives the full progression used here and in
\sect{sec:finite},
\[
              a_m\equiv N_m\pmod{m/\gcd(m,d-1)} .
\]
Rounding down costs less than \(m\). At \(m=w\), coprimality of
\(w,d\) gives \(w\mid N_w\) and hence \(a_w=0\). Otherwise
\(\eta_m\ge1/m\) and \eqref{eq:growth} give \(a_m\ge0\).
Also \(s_m<dm\) gives \(b_m\ge0\).

At \(m=3\) we need the much smaller tangent count allowed by the
ternary endpoint. The largest integer at most \(12\) satisfying
\eqref{eq:congruence} belongs to \(\{10,11,12\}\), and \(d\ge6000\)
gives \(b_3\ge0\).

A tangent on the cut becomes a multiplier on the trace. Thus the
number \(k\) of tangents cut is the decrease in the tangent count,
whereas the number \(j_{\rm on}\) of multipliers cut is the decrease
in the total count,
\[
 k=a_t-a_m,\qquad j_{\rm on}=(a_t+b_t)-(a_m+b_m)=b_t+k-b_m .
\]
Both must accommodate the prescribed groups.

First let \(m\ge4\). Since \(a_t\le A_t\) and \(a_m\le A_m\),
the number of multipliers left off the cut satisfies, by
\eqref{eq:ratios} and \eqref{eq:congruence},
\begin{equation}\label{eq:leave}
 b_t-j_{\rm on}=b_m-k
  =P_m-a_t-\frac{(d-1)(m-1)}{m}a_m
  \ \ge\ A_m\frac{d-1}{mt}.
\end{equation}

The two lower bounds on the cut follow from a single estimate
on the decrease \(K=\eta_t A_t-\eta_m A_m\) before rounding.
Indeed, \(i\eta_i\) is \(i\) in high degree and
\(\min\{i,4(i-w)/3\}\) in lower degree. Its successive differences
\(\sigma=t\eta_t-m\eta_m\) lie between \(1\) and \(4/3\). Hence
\[
  1\le\frac{mK}{A_m}
     =\sigma+\left(\frac{m}{t}(d-1)-1\right)\eta_t
     \le d-\frac23 ,
\]
since \(0\le\eta_t\le1\) and \(m\ge4,\ d\ge4\).

For \(t<n-1\) rounding at \(t\) gives \(k\ge K-t\ge A_m/t-t\).
At the first removal of groups, \(t=n-1\), \eqref{eq:growth} and
\eqref{eq:first} give \(a_t/A_t\ge1-2/(dt+1)\), so
\(tk/A_m\ge d-1-2(t+d-1)/(dt+1)\ge1\).
In both cases \(a_t\le\eta_t A_t\), since \(\eta_{n-1}=1\).
Thus \(a_m>\eta_m A_m-m\) gives \(k\le K+m\).

For the multiplier count we write \(s_i=i+(d-1)(i-1)\) in
\eqref{eq:current}. Subtracting the totals at \(t\) and \(m\)
and using \eqref{eq:ratios} gives
\[
 t j_{\rm on}=(d-1)\left(d A_m-mk-\frac{a_m}{m}\right)+\Delta_t+e_t .
\]
The upper bound on \(k\) leaves at least
\((2/3-1/m)A_m-m^2\) in parentheses. Since \(2/3-1/m\ge5/12\),
\(\Delta_t\ge0\) and \(e_t\ge-3\), we obtain
\[
            j_{\rm on}\ge(d-1)\left(\frac{5A_m}{12t}-m\right)-\frac3t .
\]
By \eqref{eq:growth} both lower bounds for \(k,j_{\rm on}\) exceed
\(dt\). At the two removals we have \(\gamma\le dt\) by the bound on
\(\gamma\) in \sect{sec:first}, so all the required linked members
can go on the cut. Equation~\eqref{eq:leave} and \(a_m\ge0\) give
the complementary bounds \(j_{\rm on}\le b_t,\ k\le a_t\).

The step to the ternary endpoint has a different rounding rule.
For \(t=4,\ m=3\), we have \(A_4/2\le a_4\le A_4\) by
\eqref{eq:first} or the rounding rule, and \(a_3\le A_3\).
Thus \eqref{eq:leave} holds and \(k\ge A_4/2-12\). Also
\(b_4\ge(d-1)A_4/4-1\) by \eqref{eq:current}, and \(b_3\le P_3\).
Since \(j_{\rm on}\ge b_4-P_3\), the required lower bounds follow from
\[
         A_4/2-12>4d,\qquad (d-1)A_4/4-1-P_3>4d .
\]
Both inequalities follow on substituting
\(A_4=(d+1)(d+2)(d+3)/(24d)\) and using \(d\ge6000\).
If \(n=5\), the \(H_2\) links reach three variables, where
Proposition~\ref{prop:ternary} applies since
\(p\le(3(d-1)+3)/4\le d\).

\subsection{Residual estimates and termination}\label{sec:termination}

With the cuts determined, we can estimate the residual codimensions.
At each later step the nonfree residual consists of \(k\) tangents
and \(j_{\rm on}\) multipliers of degree \(d-1\), grouped as above.
Here \(F=d a_m+b_t-j_{\rm on}\) comes from \(a_m\) free cofactor
lists and \(b_t-j_{\rm on}\) free lines. With no enlargement and
an exact next trace, \sect{sec:cut} gives the available codimension
\begin{equation}\label{eq:laterroom}
 \begin{aligned}
 d a_m+b_t-j_{\rm on}-e_t
   &=P_m-a_t+\left(1+\frac{d-1}{m}\right)a_m-e_t\\
   &\ge (1-1/d-1/t)P_m-3\ \ge\ P_m/3 .
 \end{aligned}
\end{equation}
Here we used \eqref{eq:leave} and \(a_t\le A_t\). For \(m\ge5\)
each individual dimension is at most \(3dt\), so \eqref{eq:growth}
and \eqref{eq:margin} give independence directly.

For \(m=3,4\) we have \(d\ge6000\). Here we separate the two
insertion estimates. The tangent groups and ordinary tangents go
first, with total charge at most \(A_t s(t,d-1)\le(t-1)P_t\).
The residual ambient dimension is \(tdP_t/(t+d-1)\). Subtraction
leaves at least
\[
   \left(1-\frac{t(t-1)}{t+d-1}\right)P_t>0.9P_t>(3dt)^2 ,
\]
using \(P_4\ge d^3/24\) and \(P_5\ge d^4/120\). For the multiplier
groups and ordinary multipliers the target sizes are at most \(3t\).
Now \eqref{eq:laterroom} exceeds \((3t)(3dt)\) by \(P_3\ge d^2/6\)
and the bound on \(P_4\). Thus the nonfree part is independent in
all cases. The free additions give maximal residual rank.

At \(w\) the multiplier list has exact charge, and specialization
to powers gives maximal rank by \sect{sec:bases}. In high degree
the last trace is ternary and Proposition~\ref{prop:ternary} applies.
Working back from either endpoint, we have exact next traces by
\eqref{eq:current} and \eqref{eq:congruence}, so any discrepancy
at these cuts lies in the residual.
At the first cut \eqref{eq:sign} holds by construction. Thus
\eqref{eq:cut} proves both critical assertions and completes the
proof of Proposition~\ref{prop:uniform}.

\section{The finite domain and the first calculation}\label{sec:finite}

The part left by Proposition~\ref{prop:uniform} consists exactly of
the formats \((n,d)\) with
\[
                4\le d<6000,\qquad 5\le n<4w(d)+2 .
\]
Computing the least \(w(d)\) gives
\(\sum_{d=4}^{5999}(4w(d)-3)=193668\) formats. Even here the
preceding argument often works with the actual counts. Since traces
can be reused in a fixed degree, the first calculation in
\code{verify.py} builds a table of exact traces. The second allows
a discrepancy on either side of a cut and treats both sides
recursively.

An entry \((a,b)\) in dimension \(t\) asserts independence of an
ordinary list of \(T,B\) spaces with \(s_t a+tb=N_t\).
The table is built in increasing dimension by \code{finite\_row}.
Starting from \(N_1=1\), we multiply \(N_{t-1}\) by \((t+d-1)/(t-1)\)
to get \(N_t\). The routine \code{exact\_count} finds the largest
term of the progression in \sect{sec:counts} within a given upper
bound on \(a\), computing the residue by modular inversion after
division of \eqref{eq:congruence} by \(\gcd(t,d-1)\).
Both counts must be nonnegative.

An initial entry can come from the ten restrictions of
Proposition~\ref{prop:ternary} at \(t=3\), or from a pure \(B\)
list of exact charge in the double point ranges of \sect{sec:bases}.
Suppose now that \((a',b')\) has been proved in dimension \(t-1\).
As in \sect{sec:counts}, the cut involves \(k=a-a'\) tangents and
\(j_{\rm on}=(a+b)-(a'+b')\) multipliers. Since \(s_t a+tb=N_t\),
the condition \(j_{\rm on}\ge0\) is precisely
\[
              a\le\frac{N_t-t(a'+b')}{(t-1)(d-1)} .
\]
When an extension fails or yields only multipliers,
\code{finite\_row} also tries the smaller of this bound and the
original one.

In degree \(d-1\) the residual ambient dimension is \(N_t d/(t+d-1)\).
The routine \code{step} checks the counts, the exact trace and the
charge identity. For the \(k,j_{\rm on}\) nonfree summands,
\code{fits} tests \eqref{eq:margin} or its one-family improvement
before the last member of each batch. The \(a'\) cofactor lists and
\(b-j_{\rm on}\) lines are free. Every extension uses a previously
proved entry.

To apply the table to a critical rank we first choose the number
\(a\) of products off the cut and the counts \(p,q\) of the two
kinds of groups in \sect{sec:first}. As before, the trace discrepancy
\(e\) must satisfy \eqref{eq:sign}. The trace charge \(N(n-1,d)+e\) is
\[
                 (n-1)r+(d-1)(n-2)a-4p-11q .
\]
The groups must fit among the \(a\) products and meet the degree
and variable requirements. In the residual rank test we insert
\(r-a\) ordinary tangents, then \(q\) limiting groups of charge
\(3d+11\) and \(p\) of charge \(2d+4\). The \(a-2p-3q\) ordinary
cofactor lists are free by Lemma~\ref{lem:cofactor}. The routine
\code{root\_check} tests the numerical constraints and calls
\code{fits} for the insertion bounds.

When groups are present, agreement with the counts of a table
entry does not yet prove the trace assertion. Cutting every linked
tangent at the next step gives the tabulated numbers, but some
multipliers are still linked. A second cut through all linked
multipliers leaves an ordinary list to which the table applies.
For \(n=5\) the first of these steps already reaches three variables.
If links remain, Proposition~\ref{prop:ternary} must apply with
the specified \(p\) pairs.

Let \(s'=s(t,d-1)\) and \(\gamma=2p+3q\). The table gives the
nonfree residual batches as pairs (number, dimension). At each
cut \code{step} recomputes \(k,j_{\rm on}\).
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Input links & Tangent batches & Multiplier batches\\
\midrule
None & \((k,s')\) & \((j_{\rm on},t)\)\\
Tangents & \((q,3s'-11),(p,2s'-4),(k-\gamma,s')\) & \((j_{\rm on},t)\)\\
Multipliers & \((k,s')\) & \((q,3t),(p,2t),(j_{\rm on}-\gamma,t)\)\\
\bottomrule
\end{tabular}
\end{center}
Since the next trace has exact charge, adding the free charge
\(da'+b-j_{\rm on}\) to these batches must give \(N(t,d-1)\) plus
the current discrepancy. The routine \code{step} checks this identity.
Even for positive discrepancy, independence of the nonfree part
suffices since the free columns then fill the space.

This proves both critical assertions in \(192836\) formats. The
second calculation treats the \(832\) remaining formats and repeats
the three cases \((6,53),(6,55),(6,59)\). Thus the union has
\(192836+835-3=193668\) formats, exhausting the domain determined
by \(w(d)\).

\section{The recursive finite calculation}\label{sec:recursive}

When the residual is too close to capacity for Lemma~\ref{lem:insert},
we restrict it in turn. At each cut we seek maximal rank on the trace
and independence of the nonfree residual, even after the enlargements
of \sect{sec:multiple}. Independence lets us undo the enlargements
before adding the free columns.

Since the assertions concern general data, it suffices to remember
the types of spaces and the prescribed sharing of factors. In a
state \((n,d,a,b,z,g,h,w,y,u)\), the current number of variables
is \(n\), and \(a,b,z\) count the spaces \(T,B,Z\), respectively.
The tangent and multiplier counts in the preceding two sections
included members of groups. Here we count them separately, recording
in \(g,h,w\) the sizes of the \(G,H,W\) groups of \sect{sec:cores}.
The tuple \(w\) is unrelated to \(w(d)\).

The flag \(y=1\) adds one \(Y\), \(y=-1\) adds one \(B^*\), and
\(y=0\) adds neither. Positive \(u\) adds one \(E_u\). With brackets
for indicators, the charge is
\[
\begin{aligned}
 c={}&\left(a+\sum_{k\in g}k+[y=1]\right)s(n,d)
       -\sum_{k\in g}\delta_k\\
     &+\left(b+\sum_{k\in h}k+[y=-1]\right)n+z(2n-1)\\
     &+\sum_{k\in w}\bigl(k(d+1)+\delta_k\bigr)+[u>0]s(n,d-u).
\end{aligned}
\]
Sums over tuples include repetitions. The assertion attached to
the state is that the general sum has rank \(\min(c,N(n,d))\).

We require \(n,d\ge3\), nonnegative \(a,b,z\), \(0\le u\le d-2\),
and at most one nonzero entry among \(u,y\), with \(y\in\{-1,0,1\}\).
Each group has size at least two. For \(g,w\) we need \(n\ge2k\).
For \(h\) we need \(d\ge4\) and either \(n\ge2k\) or \(k=2\).
These are precisely the conditions tested by \code{valid}.

\subsection{Allocation at a root}\label{sec:root}

At the root we start with \(r\) ordinary products. Suppose \(f\)
stay off the cut. Among these we form the \(G\) groups specified by
\(g\) and, if \(u>0\), give one further product a multiple projection.
This leaves \(a=f-\sum_{k\in g} k-[u>0]\) ordinary products off the
cut. The trace consists of their \(a\) tangents, \(r-f\) ordinary
multipliers, the \(G\) groups and the indicated \(E_u\). Its charge is
\[
       (n-1)r+(d-1)(n-2)f-(n-2)u-\sum_{k\in g}\delta_k .
\]
To test the residual rank, we use \(r-f\) ordinary tangents, the
limiting space \(W_k\) for each \(G_k\), and, when \(u>0\), the
containing space supplied by Lemma~\ref{lem:multiple}. This last
space is an ordinary tangent for \(u=1,2\) and, after specialization,
a \(Y\) for \(u\ge3\). Denote the resulting nonfree state by \(R\).

For \(u>0\) the excess of the containing space over the sum
in \eqref{eq:multiple} is
\[
 D_{\rm drop}=s(n,d-1)-\bigl(s(n,d)-s(n-1,d-u)\bigr)
             =(d-1-u)(n-2)
\]
dimensions. For \(u=0\) we put \(D_{\rm drop}=0\). Independence
of \(R\) allows this subtraction before we add the \(a\) free
cofactor lists of total charge \(F=da\). The minor argument of
\sect{sec:cut} carries the bound back to general nonzero lift parameters.

Each proposed allocation must have legal counts, satisfy
\eqref{eq:sign} and leave \(R\) subabundant. Expressing a loss
divided by four as a sum of triangular numbers merely proposes
a tuple \(g\). Each resulting group is charged and checked separately.

\begin{example}\label{ex:six}
We return to the sextics \((6,6,15)\) of \sect{sec:strategy}.
Here \(f=7,\ u=1\) and there are no groups. Six ordinary tangents,
eight multipliers and \(E_1\) give \(6\cdot25+8\cdot5+21=211\)
on the trace. The enlarged residual has nine ordinary tangents of
charge \(26\) each, independent by induction in degree five. The
product with a multiple projection contributes only \(31-21=10\),
so we subtract \(16\) and add six free lists of size six. This
gives residual charge \(254\). It remains to justify the trace
rank in the calculation
\[
       \min(211,210)+\min(234-16+36,252)=210+252=462 .
\]
On the next restriction two ordinary tangents stay off the cut
and two of the eight multipliers are paired. This gives two
tangents, ten multipliers and one \(Z\) in four variables, of charge
\(2\cdot19+10\cdot4+7=85\) in dimension \(84\). On the residual side,
cutting \(E_1\) brings the total to five ordinary tangents. These
are independent by induction, and the free columns contribute
\(2\cdot6+8+1=21\) more dimensions.

For the four-variable trace the recursion cuts both tangents and
the incoming pair. Seven ordinary multipliers stay off the cut,
two of them forming a new pair. The ternary trace thus has eight
ordinary multipliers and one pair, and the nonfree residual in
degree five has two ordinary tangents and four ordinary multipliers.
The recursive tests give ranks \(28\) and \(48\), respectively.
The eight free columns bring the residual rank to \(56\). Thus the
four-variable trace has rank \(28+56=84\), and the first trace has rank
\(84+(5\cdot21+21)=210\), as required.
\end{example}

\subsection{Cuts in at least four variables and degree at least four}\label{sec:cuts}

Let \(m=n-1\). As in the example, a cut gives a trace state \(T\)
in fewer variables and an enlarged nonfree residual \(R\) of lower
degree. Here \(T\) denotes the entire trace, and \(t\) now counts
the ordinary tangents left off the cut.

Of the \(j_{\rm off}\) ordinary multipliers off the cut, \(2\ell\)
form pairs giving \(\ell\) copies of \(Z\) on the trace. Each incoming
\(Z\) is itself cut as in \sect{sec:pair}, contributing one multiplier
on each side. Thus the ordinary spaces and the pairs contribute the
following counts to the two states proposed by \code{cuts}.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Type & Trace & Nonfree residual\\
\midrule
Ordinary tangents & \(t\) & \(a-t\)\\
Ordinary \(B\) & \(a-t+j_{\rm off}-2\ell+z\) & \(b-j_{\rm off}+z\)\\
\(Z\) & \(\ell\) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}
Their free charge is \(dt+j_{\rm off}+\ell\), from \(t\) cofactor lists,
\(j_{\rm off}-2\ell\) individual products and \(\ell\) triples.

For the groups, the common factors determine which links survive.
Cutting every \(G\) at one common factor per group gives \(H\) on
the trace and \(G\) in the residual. A cut through a common factor
of an \(H\) gives zero trace and \(H\) in the residual. For \(d=4\)
the latter consists of ordinary multipliers. Alternatively a whole
\(H_2\) may stay off the cut, retaining \(H_2\) in the trace and
adding two free residual dimensions.

If groups of type \(W\) occur, we allow the cut only when \(m\ge2k\)
for every \(W_k\) in the list. Each such group then projects
injectively for general data and contributes no residual columns.

For the possible exceptional space we use \sect{sec:multiple}.
Cutting the repeated letter of \(E_u\) gives zero trace. In \(R\)
we have an ordinary tangent for \(u=1\) or a \(Y\) for \(u>1\).
This time the entire space before enlargement went into the residual,
so the excess to subtract before free insertion is
\(D_{\rm drop}=s(n,d-1)-s(n,d-u)=(u-1)(n-1)\).
A \(Y\) gives \(B^*\) on the trace and \(Y\) in \(R\), while a
\(B^*\) gives only \(B^*\) in \(R\).

The proposed states determine the allocation, so it can be verified
independently of the search. The ordinary tangent and \(Z\) counts
on the trace give \(t,\ell\). If \(b_T\) counts ordinary trace
multipliers, the table gives \(j_{\rm off}=b_T-(a-t)-z+2\ell\).
The number \(p\) of \(H_2\)'s left off is the length of the trace
\(H\) tuple minus the length of \(g\).

With \(D_{\rm drop}=0\) when \(u=0\), the total free charge is
\(F=dt+j_{\rm off}+\ell+2p\). Both states must be proved, with
\(c_R\le N(n,d-1)\). At a root and at every such later cut,
\code{decode} checks the recovered allocation, both full lists,
\eqref{eq:sign} and \(0\le D_{\rm drop}\le c_R\). It verifies
\(c_T+c_R-D_{\rm drop}+F=c\) and checks directly that the shortfall
of \sect{sec:cut} vanishes,
\[
  \min(c_T,N(m,d))+\min(c_R-D_{\rm drop}+F,N(n,d-1))=\min(c,N(n,d)).
\]
Thus candidate ordering and bounds on the search width play no
part in the rank inference.

\subsection{The last cuts}\label{sec:last}

In three variables we can treat the binary trace directly. For
cubics we do the same for the quadratic residual. The two arguments
apply to the following lists.

\paragraph{Three variables and \(d\ge4\).}
Here we assume there are no \(G,W,E_u\) entries. Every \(H\)
is an \(H_2\), and the program requires \(d\ge5\) if any occur.
All tangents and all spaces of types \(Z,Y,B^*\) are cut as in
Sections~\ref{sec:cut} and \ref{sec:multiple}. Suppose \(f\)
ordinary multipliers and \(p\) whole \(H_2\)'s stay off the cut.
Of the ordinary ones, \(2\ell\le f\) are paired to give \(\ell\)
copies of \(Z\). All remaining multipliers have the cutting factor,
shared within each remaining \(H_2\). The \(f+2p\) multipliers off
the cut have trace charge \(2(f+2p)-\ell\) and free residual
charge \(f+2p+\ell\) by \sect{sec:binary}. Thus the binary trace
has maximal rank for charge
\[
                     2(a+z+[y=1]+f+2p)-\ell .
\]
The nonfree residual retains \(a\) tangents, \(b+z-f\) ordinary
multipliers, the surviving \(H_2\)'s and the same flag \(y\).
In particular \(Y\) contributes both a power multiplier to the trace
and a lower-degree \(Y\) to the residual. The routine
\code{decode\_binary} tests the rank identity for \(\ell=0\) or \(1\)
with \(2\ell\le f\) and verifies conservation of charge for the
successful choice.

\paragraph{Cubics in \(n\ge4\) variables.}
The following two cuts apply only to subabundant lists with no
\(Z,H,W,E_u\) entries. All ordinary tangents and multipliers stay
off the cut, giving free residuals of combined charge \(3a+b\).

\begin{enumerate}
\item Suppose \(g\) is nonempty and \(y=0\). We cut one \(G_k\)
at its unique common factor. Its trace consists of \(k\) ordinary
multipliers and its quadratic residual is \(V\) times the span
of the \(2k\) private letters, of dimension \(2kn-\binom{2k}{2}\).
Every other \(G_j\) stays off the cut and gives \(G_j\) on the trace.
Its \(3j\) residual omissions are the common letter times each of
the \(2j\) private letters and the \(j\) private quadratics.

To separate the omissions from the first quadratic space, we
require that the sum of \(2j+1\) over the other groups be at most
\(n-2k\). Take \(2k\) coordinates for the first private letters
and disjoint sets of \(2j+1\) remaining coordinates for the other
groups. Their omissions are distinct monomials, independent modulo
the first space. The trace parameters are separately free within
each type, and the residual test needs no extra coordinate for the
cutting direction.

\item With no \(G\) and a single \(Y\) or \(B^*\), the construction of
\sect{sec:multiple} gives a single quadratic residual space of dimension
\(2n-1\) or \(n\), respectively. The trace receives \(B^*\) in the
first case and nothing in the second.
\end{enumerate}

In either case the trace must be independent. Adding \(3a+b\) to
the special dimension just computed gives the residual charge.
The program independently recovers it by subtracting the trace charge
from the parent charge and compares it with \(N(n,2)\). The smallest
difference between capacity and charge in the \(202\) applications
is four. Thus the free
columns of \sect{sec:free} complete the independent residual list.

\subsection{Other tests and termination}\label{sec:wellfounded}

Some states need no further cut. The initial cases and strong
induction settle lists of ordinary tangents. For ordinary multipliers
alone, specialization to powers allows us to invoke the double point
theorem in the stated ranges. A mixed ordinary list is independent
if enlarging each multiplier to a separate tangent gives a subabundant
tangent list covered by induction.

For insertion we order batches by decreasing charge and use
\eqref{eq:margin} or the one-family improvement. A first batch of
ordinary tangents may instead be justified by the theorem in a
smaller format. Promotion as in \sect{sec:cores} requires independence
of the containing state. Finally, a matrix certificate can prove
the rank directly, as explained in \sect{sec:matrix}.

At each root we either make a cut or evaluate the full differential.
Every cut decreases \(n+d\), and promotion, the only other transition,
removes all \(W\)'s. Thus \((n+d,\#W)\) decreases lexicographically,
and every auxiliary state has smaller \(n+d\) than its root.
A repeated state asserts maximal rank for general data, so its
realizations in separate specializations need not agree. For each
critical rank the program requires a successful derivation and
checks every selected rule, all its descendants and the ranks at
all matrix leaves.

\section{Matrix certificates and conclusion}\label{sec:matrix}

A matrix test settles a rank assertion by exhibiting one choice
of the factors. This suffices because the matrix entries are
polynomials over \(\mathbb Z\) in the factor data. A minor nonzero
modulo a prime remains nonzero over the integers after lifting the
data. For the extension field we give an explicit integer evaluation
below. In either case the complex rank is at least the computed rank,
and the dimension count bounds the generic rank from above by the
target. Even a point on a special locus can therefore witness the
required nonempty open condition.

There are two cases in which we evaluate the full differential at
the root, \((n,d,r)=(12,5,78)\) and \((6,11,78)\). In both cases
\(s=56\) and \(N=4368\), so the critical ranks coincide. The other
\(148\) matrices concern distinct auxiliary states of ambient dimension
at most \(2925\). All test points are explicit. Seeds of the standard
library generator select integers, and the proof uses only the ranks
attained at the selected points.

\subsection{Constructing the columns}\label{sec:columns}

The rows are indexed by monomials. Giving variable \(i\) the code
\((d+1)^i\), starting at \(i=0\), makes multiplication of monomials
correspond to addition of codes. This encoding is injective through
degree \(d\), since every base-\((d+1)\) digit is at most \(d\).
Combinations with replacement enumerate the degree \(d\) monomials.
The coefficient dictionary of a product is obtained from the
constant 1 by convolution with one linear factor at a time.

There are two kinds of columns. The first are products of degree
\(d-1\) multiplied by each coordinate in turn. For \(T\) the products are
the omissions of individual factors. The spaces \(B\) and \(Z\)
supply one and two multipliers, respectively.

The common products \(U\) in the two families \(G,H\) have degrees
\(d-2\) and \(d-3\), respectively. For \(G_k\) we take every
single-factor omission of each \(UP_i\), including \((U/u)P_i\)
for each labelled factor \(u\) of \(U\). For \(H_k\) the multipliers
are \(UP_i\). The space \(Y\) supplies the \(d\)
monomials of degree \(d-1\) in a basis of its plane, and \(B^*\)
the power multiplier. For \(E_u\) each omission from a list of
length \(d-u\) is multiplied by \(u\) further copies of the first
factor of the original list.

The other columns, those of \(W_k\) in Lemma~\ref{lem:W}, already
have degree \(d\). Here the first shared factor is distinguished.
The routine \code{lists} builds both lists, reusing each shared
parameter wherever it occurs. For ordinary tangents the target
dimension accounts for the scaling relations among the columns.

\subsection{Exact arithmetic and an integer lift}\label{sec:arithmetic}

For auxiliary states with \(n<10\) we work modulo \(8191\).
The program verifies primality of \(p=8191=2^{13}-1\) by trial
division. Each factor has first coefficient one, followed by residues
from seed \(1\). Packing a column with \(27\) bits per entry lets
us update all its rows in one pivot step. Each new pivot is normalized
by modular inversion. To cancel a leading entry \(a\) we add \(p-a\)
times the normalized pivot. Each slot before reduction is bounded
by \(p^2+p<2^{26}\).

The shape of the prime makes reduction particularly simple. Splitting
a slot at \(13\) bits and adding the high and low parts preserves its
residue since \(2^{13}\equiv1\pmod p\). The result is at most \(2p\)
after one such addition and at most \(p\) after two. Adding one in
each slot detects \(p\) by its carry into bit \(13\), so the final
mask replaces \(p\) by zero. The slot width keeps all shifts, additions
and masks separate. The checker verifies normalization and a strict
decrease of the leading index after cancellation.

For \(n\ge10\) the factors are nonzero integral vectors of zeros
and ones, and we reduce modulo two. The auxiliary candidate seeds
are \(1,\ldots,16\). The full differential at \((12,5,78)\) uses
seed~\(6\). Here addition of polynomials is symmetric difference
of their supports. Multiplication by a variable sends distinct
surviving monomials to distinct rows. Exclusive-or with a pivot
column having the same leading bit cancels that bit. The full
differential reaches rank \(4368\).

The other full differential, at \((6,11,78)\), uses seed \(237\)
and three-bit coefficients in \(\F_8=\F_2[v]/(v^3+v+1)\).
The cubic has no root in \(\F_2\). In the basis \(1,v,v^2\),
multiplication by \(v\) shifts the two low bits up and sends the
upper bit to both lower positions within each slot. Each factor has
first coefficient one and is distinct from the others in its product.
The seven nonzero multiples of a pivot are indexed by their leading
coefficient. The program checks the index permutation and the
leading entries, so exclusive-or with the indicated multiple cancels
the leading coefficient. After the first \(j\) products the required
rank is exactly \(56j\), and the program checks it at every step
through \(j=78\).

\paragraph{An integral specialization.}
To pass from the last calculation to an integer point, we read each
three-bit factor coefficient as an integer polynomial in \(v\) of
degree at most two with binary coefficients. The witnessed minor
of size \(K=4368\) is a nonzero polynomial \(D(v)\in\mathbb Z[v]\),
since its reduction in the indicated field is nonzero. Write
\(\|\cdot\|_1\) for the sum of absolute values of the coefficients.
Each linear factor has norm at most \(3n\) counting all variables,
so each entry of the differential has norm at most \((3n)^{d-1}\).
Expanding the determinant gives
\[
        \|D\|_1\le K!(3n)^{(d-1)K}\le\bigl(K(3n)^{d-1}\bigr)^K .
\]
It therefore suffices to evaluate at an integer larger than this
bound. We take
\[
                       v=1+\bigl(K(3n)^{d-1}\bigr)^K .
\]
If \(D\) has degree \(b>0\), its leading term has absolute value at
least \(v^b\), while the sum of absolute values of the smaller terms
is at most \(\|D\|_1v^{b-1}<v^b\). The constant case is immediate.
This gives an integer point of full rank without embedding the finite
field in \(\C\) or expanding the large integers. The norm estimate and
the specialization are mathematical deductions from the computed minor.

\subsection{Exhaustion of the formats}\label{sec:exhaustion}

The second calculation checks \(1628\) distinct critical ranks across
its \(835\) formats, counting each integral quotient once. The following
table partitions all \(73216\) distinct auxiliary states by the rule
used to prove them.
\begin{center}
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
Rule & States & Rule & States\\
\midrule
General cut & \(28767\) & Ordinary tangents & \(1216\)\\
Binary trace & \(23607\) & Powers & \(1326\)\\
Containment & \(12303\) & Cubic cut & \(202\)\\
Insertion bound & \(5628\) & Matrix & \(148\)\\
Promotion & \(19\) & Total & \(73216\)\\
\bottomrule
\end{tabular}
\end{center}
All \(150\) matrices, including the two full differentials, attain
their targets. Of these, \(47\) use reduction modulo \(8191\), \(102\)
use binary reduction and one uses the extension field.

The finite proof combines these rank certificates with the integer
transitions in Sections~\ref{sec:finite} and~\ref{sec:recursive}.
The checks on sample chains of the unbounded ranges play no role in
the proof of Proposition~\ref{prop:uniform}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
We can now complete the induction on \(n+d\) begun with the cases
of \sect{sec:bases}. Proposition~\ref{prop:uniform} and the two
finite calculations exhaust the range \(n\ge5,\ d\ge4\). Whenever
we appeal to the ordinary tangent assertion on a trace or a residual,
the value of \(n+d\) is strictly smaller, even if the new format
also belongs to the finite domain. Thus both critical assertions
hold at each induction step. The differential argument of
\sect{sec:diff} gives the result for every positive \(r\), and the
quadratic rank calculation gives the stated exception. Passing to
projective space subtracts one in every case.
\end{proof}

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}